\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Logarithmic phase in the conditional absorption sensitivity of a near-extremal Kerr mode},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}

\newcommand{\Ree}{\operatorname{Re}}
\newcommand{\Imm}{\operatorname{Im}}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\epsilon}
\title{Logarithmic phase in the conditional absorption sensitivity of a near-extremal Kerr mode}
\author{Lin Tao\\ Independent Researcher, Shanghai, China\\ \small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}\\ \small \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the instantaneous frequency sensitivity of the local principal spin $-2$, $\ell=m=2$ fundamental Kerr quasinormal mode along a stipulated single-mode absorption trajectory. Although the leading near-extremal scaling cancels the apparent divergence of the spin derivative, the sensitivity has no unique limit: exterior reflection generates a nonconstant compact logarithmic-phase cluster set. The key estimate transfers the reflected matching equation to the actual separated spectral root with a controlled logarithmic derivative. We establish holomorphic boundary data, use a fixed physical overlap point on each relative complex extremality disk, and apply Cauchy's estimate to a uniform root error. The cluster set has strictly positive diameter even though the reflection coefficient is small. The result also holds under the alternative instantaneous complex-frequency flux ratio of May et al.; it concerns the specified local spectral branch, not full nonlinear evolution.
\end{abstract}

\section{Spectral contract and main theorem}
Let $M$ and $J$ be the black-hole mass and angular momentum, $\chi=J/M^2$, and $\eps=\sqrt{1-\chi^2}>0$. We normalize the separated spectral problem to mass one, denote its dimensionless frequency by $W=M\omega$, set $a=\chi=\sqrt{1-\eps^2}$, and use $s=-2$, $m=2$ and the convention $e^{-i\omega t+im\phi}$. The dimensionless horizon angular velocity and surface gravity are
\[
 \Omega_H=\frac{a}{2(1+\eps)},\qquad
 \kappa=\frac{\eps}{2(1+\eps)}.
\]
The frequency refers to a regular angular mode and a radial solution ingoing at the future horizon and analytic-outgoing at infinity. Below the latter condition is defined by continuation of the normalized outgoing solution from upper-half frequencies, not by prescribing an arbitrary growing wave on the real line.

We ask a local, conditional question. Stipulate the instantaneous monochromatic flux ratio $\dd J/\dd M=m/\Ree\omega$, so that the spin trajectory and relative frequency sensitivity are
\begin{equation}\label{eq:sens}
 L=\frac{\dd\chi}{\dd\log M}=\frac{m}{\Ree W}-2\chi,\qquad
 \mathcal S_{\rm phys}=-1+\frac{W_\chi}{W}L .
\end{equation}
Here $\mathcal S_{\rm phys}$ is the differential ratio of the dimensional frequency $W/M$ and mass, not a selected global logarithm. An alternative complex single-mode flux ratio from May et al.~\cite[Eq.~(64)]{May} gives
\begin{equation}\label{eq:may}
 \widetilde L=\frac{m\Ree W}{|W|^2}-2\chi .
\end{equation}
Both are used solely as stipulated local trajectories.

Let $A_*$ be the lowest regular fixed-$m$ spin-weighted angular eigenvalue at angular parameter $c=1$ in the convention of Eq.~\eqref{eq:angular} below. Set $d=\sqrt{19/4-A_*}$ and define the fundamental throat coordinate by
\begin{equation}\label{eq:nu}
 \nu=\frac{W-m\Omega_H}{\kappa}=m-d-i/2+b.
\end{equation}
The precise family is selected by the fixed disk $|b|<10^{-3}$; we do not identify it with a global continuation from small spin.

For real positive $\eps$ put $\zeta(\eps)=B e^{i(\phi_0-2d\log\eps)}$, where $\phi_0$ is a constant fixed by the connection coefficient in Eq.~\eqref{eq:C}, and
\begin{equation}\label{eq:B}
 B=\sqrt{\frac d\pi(1-e^{-4\pi d})}\,
 \frac{\cosh(\pi(m-d))}{\cosh(\pi(m+d))}.
\end{equation}
Write
\begin{equation}\label{eq:f}
 G(b)=\frac{\Gamma(1-ib)\Gamma(2id)}{\Gamma(2id-ib)},\quad
 f(\zeta)=\zeta G(f(\zeta)),\quad f(0)=0,
\end{equation}
where the small fixed point is uniquely defined on a neighborhood of $|\zeta|\le2B$. Finally set
\[
 p_0=-d-i/2,\qquad P=p_0+f(\zeta),\qquad
 V=P-2id\zeta f'(\zeta),\qquad
 \mathcal S(\zeta)=-1+\tfrac12\Ree(P)V.
\]

\begin{theorem}\label{thm:main}
There exists $\eps_*>0$ such that for $0<\eps<\eps_*$ the actual separated Kerr spectral problem has exactly one simple radial characteristic root in the disk \eqref{eq:nu}, $|b|<10^{-3}$, on the indicated regular angular branch. Uniformly as $\eps\downarrow0$,
\begin{align}
 b(\eps)&=f(\zeta(\eps))+O(\sqrt\eps),\label{eq:rootval}\\
 \eps b'(\eps)&=-2id\zeta(\eps)f'(\zeta(\eps))+O(\sqrt\eps),\label{eq:mainb}\\
 \mathcal S_{\rm phys}(\chi)&=\mathcal S(\zeta(\eps))+O(\sqrt\eps).\label{eq:mainS}
\end{align}
The cluster set of $\mathcal S_{\rm phys}$ at $\chi=1$ is exactly $\mathcal S(\{|\zeta|=B\})$, with diameter strictly greater than $7B>7e^{-4\pi}/3$. In particular the sensitivity is bounded but does not converge. Its cluster set is unchanged under \eqref{eq:may}. The constant $-1+d^2/2+id/4$ is the reflection-free value, not the limit for the actual root.
\end{theorem}
We prove the result directly from the separated boundary problem. The cutoff is existential, determined by finite uniform bounds, not a numerical spin threshold.

\section{Angular branch and matched connection factors}
In $\mu=\cos\theta$, $c=aW$, the regular angular equation is
\begin{equation}\label{eq:angular}
 [(1-\mu^2)S']'+\left[c^2\mu^2-2cs\mu+s+A-
 \frac{(m+s\mu)^2}{1-\mu^2}\right]S=0.
\end{equation}
At $c=0$ the first two fixed-$m$ eigenvalues are $4$ and $10$. The operator perturbation at $c=1$ is multiplication by $-\mu^2-4\mu\in[-5,3]$. The regular trial $(1+\mu)^2$ has expectations $2/3$ and $11/21$ for $\mu$ and $\mu^2$, respectively, with respect to its squared norm density. The min--max principle yields $-1\le A_*\le 17/21$ and the next eigenvalue at least $5$. Ground simplicity follows from the regular fixed-$m$ Sturm--Liouville domain. Thus
\begin{equation}\label{eq:d}
 1.9<d<2.4 .
\end{equation}
The bounded analytic change in the operator for complex $c$ has norm at most $|c^2-1|+4|c-1|$. A resolvent Neumann series on the circle of radius one about $A_*$ preserves its rank-one Riesz projection in a fixed complex neighborhood. This gives an analytic simple eigenvalue $A(c)=A_*+O(|c-1|)$ there.

Let $x=r-1$, $\Delta=x^2-\eps^2$, $K=((1+x)^2+a^2)W-am$ and $\Lambda=A+a^2W^2-2amW$. The radial Teukolsky equation, in the same convention as \cite[Supplement, S1]{Zhang}, is
\begin{equation}\label{eq:radial}
 \Delta R''+2(s+1)xR'+
 \left[\frac{K^2-2isxK}{\Delta}+4isW(1+x)-\Lambda\right]R=0 .
\end{equation}
Equations \eqref{eq:nu} and \eqref{eq:angular} fix an analytic coefficient family near $\eps=0$ for $b$ on a neighborhood of $|b|\le10^{-3}$: $a$ is the branch with $a(0)=1$, $W=m/2+O(|\eps|)$, and $\Lambda=\Lambda_*+O(|\eps|)$ with $\Lambda_*=A_*-3m^2/4$. In particular $m^2-\Lambda_*=(s+1/2)^2+d^2$.

Set $z=x/\eps$, $t=(z-1)/2$. The exact identity
\begin{equation}\label{eq:Kexact}
 K/\eps=\nu+W(z-1)[2+\eps(z+1)]
\end{equation}
follows from $K(\eps)=\eps\nu$. At $\eps=0$ in the scaled inner equation its leading coefficient in $t$ is $t(t+1)$, its first-derivative coefficient is $(s+1)(2t+1)$, and its potential reads
\[
 Q_t=\frac{(\nu+2mt)^2-2is(1+2t)(\nu+2mt)}{4t(t+1)}
       +2ism-\Lambda_*.
\]
Put
\begin{align*}
 \alpha&=-s-i\nu/2, & \beta&=-s+i\nu/2-im,\\
 a_h&=\tfrac12-s-im-id, & b_h&=\tfrac12-s-im+id, &
 c_h&=1-s-i\nu .
\end{align*}
Substitution of $R=t^\alpha(1+t)^\beta F$ gives the hypergeometric equation
\[
 t(t+1)F''+[c_h+(1+a_h+b_h)t]F'+a_hb_h F=0 .
\]
The leading-coefficient-one ingoing solution is therefore $t^\alpha(1+t)^\beta{}_2F_1(a_h,b_h;c_h;-t)$. Its two large-$t$ powers are $p_\pm=P_0\pm id$, $P_0=-s-1/2$, with coefficients
\begin{equation}\label{eq:I}
 I_+=\frac{\Gamma(c_h)\Gamma(2id)}{\Gamma(b_h)\Gamma(c_h-a_h)},\quad
 I_-=\frac{\Gamma(c_h)\Gamma(-2id)}{\Gamma(a_h)\Gamma(c_h-b_h)} .
\end{equation}
Here $c_h-a_h=2id-ib$, $c_h-b_h=-ib$. The connection formula is the sum of these two powers times convergent power series in $1/t$, so in a fixed small sector about the positive ray each error is $O(|t|^{-1})$ after the power normalization, including the first logarithmic derivative. These absolute normalized errors remain uniform when $I_-=0$. All factors of $I_+$ avoid poles, so $I_+$ has a positive minimum modulus on the closed $b$-disk.

At fixed $x$ the extremal outer equation reads
\[
 x^2R''+2(s+1)xR'+[m^2-\Lambda_*+(m^2+ism)x+m^2x^2/4]R=0.
\]
Substituting $R=x^{p_+}e^{imx/2}F(-imx)$ gives Kummer's equation with $a_f=1/2+s+id-im$, $b_f=1+2id$. The solution normalized outgoing at infinity is
\[
 N_f x^{p_+}e^{imx/2}U(a_f,b_f,-imx),\qquad
 N_f=(-im)^{a_f},\quad \arg(-im)=-\pi/2 .
\]
Its small-$x$ coefficients of $x^{p_+}$ and $x^{p_-}$ are
\begin{equation}\label{eq:O}
 O_+=N_f\frac{\Gamma(-2id)}{\Gamma(1/2+s-im-id)},\qquad
 O_-=N_f(-im)^{-2id}\frac{\Gamma(2id)}{\Gamma(1/2+s-im+id)}.
\end{equation}
Both are finite and nonzero. The small-$x$ Kummer connection series give $O(x)$ errors in normalized values and first logarithmic derivatives. The radial and angular boundary conditions for the true equations are justified next; neither connection coefficient alone determines a physical mode.

\section{Holomorphic true horizon and infinity data}
The needed estimate must hold in a complex neighborhood of each small positive $\eps$. It is not enough to control a real-axis root error and then differentiate its big-O. We first construct parameter-holomorphic normalized data at fixed inner and outer endpoints.

\paragraph{Horizon.}
The true $t=0$ indicial roots are $i\nu/2$ and $\alpha=-s-i\nu/2$, as follows directly from \eqref{eq:Kexact}; the second is the future-horizon ingoing exponent of $\Delta^{-s}e^{-i(W-m\Omega_H)r_*}$, with the usual tortoise coordinate. Choose leading coefficient one for $R=t^\alpha\sum_{j\ge0}c_jt^j$ and the positive-$t$ log. In Fuchsian form $t^2R''+tP_h(t)R'+Q_h(t)R=0$, the coefficients are analytic on a fixed disk $|t|<1/2$ uniformly in a sufficiently small fixed complex $\eps$ neighborhood and the $b$-disk; the other singularity is at $t=-1$. For $j\ge1$ the recurrence is
\[
 j(j-s-i\nu)c_j=-\sum_{k=1}^j[(j-k+\alpha)P_{h,k}+Q_{h,k}]c_{j-k}.
\]
Its denominator has modulus at least $j^2$ since $\Ree(-s-i\nu)\ge1.499$. Uniform coefficient Cauchy bounds imply that the divided coefficients on the right are bounded by $C r_f^{-k}$ for some fixed $C,r_f>0$. Choose $0<r_1<r_f$ with $C\sum_{k\ge1}(r_1/r_f)^k\le1$. Induction gives $|c_j|\le r_1^{-j}$, so values and derivatives at a fixed $t\in(0,r_1/2)$ are holomorphic and uniformly bounded. Continue to $t=1/2$ ($z=2$) on a fixed real regular segment. Holomorphic dependence on $\eps,b$ and a Cauchy estimate on the fixed parameter disk give $O(|\eps|)$ differences between exact and limiting data there.

\paragraph{Infinity and physical outgoing branch.}
Divide Eq.~\eqref{eq:radial} by $\Delta$. In the large-$x$ right half-plane, with parameters in a fixed small complex neighborhood of $(a,W,\Lambda)=(1,1,\Lambda_*)$, the coefficients are
\[
 p_r=2(s+1)/x+O(x^{-3}),\qquad
 q_r=W^2+(4W^2+2isW)/x+O(x^{-2}).
\]
These expansions follow from the rational coefficients of \eqref{eq:radial}; the linear $1/x$ contributions to $q_r$ are $4W^2$, $-2isW$, and $4isW$. Use right-half-plane logarithms and set
\[
 R=e^{iWx}x^\gamma V_o,\qquad\gamma=-2s-1+2iW .
\]
The constant and $1/x$ coefficients cancel after this conjugation. With $I=e^{2iWx}x^{2\gamma}\Delta^{s+1}$, the residual equation is
\begin{equation}\label{eq:outODE}
 (IV_o')'=-I J_o V_o,\qquad J_o=O(|x|^{-2}).
\end{equation}
All estimates here precede restriction to the actual analytic frequency and angular eigenvalue.

Take $\Ree x>R_0$, $\Imm x>-1$, for a sufficiently large fixed $R_0>2$. For $v=u+i\ell$, $\ell\ge0$, $\Ree W>1/2$, one has
\begin{equation}\label{eq:ratio}
 |I(v)/I(u)|\le C e^{-\ell}(1+\ell)^C.
\end{equation}
Indeed the exponential modulus is $e^{-2\Ree W\ell}$, while the ratios of powers and their arguments are controlled by $|v|\le |u|+\ell$, $|v|\ge C^{-1}|u|$, and $\Delta/x^2$ bounded above and away from zero. For the portion with negative imaginary part these bounds remain uniform because $\Ree u>R_0$ and $\Imm u>-1$. In particular this estimate is independent of the sign of $\Imm W$.

On bounded holomorphic functions in this open domain consider
\begin{equation}\label{eq:volterra}
 V_o(x)=1-\int_x^{x+i\infty}\!\int_u^{u+i\infty}
 \frac{I(v)}{I(u)}J_o(v)V_o(v)\,\dd v\,\dd u .
\end{equation}
The inner integral is bounded by $C\|V_o\|_\infty/|u|^2$ by \eqref{eq:ratio}, and the outer vertical integral of $|u|^{-2}$ is at most $C/|x|$. Thus the map is a strict contraction when $R_0$ is large enough. Write the integrals using positive real vertical ray parameters; uniform local domination and the convergent iteration prove joint holomorphy in $x$ and the complex coefficients. Differentiation of the anchored integrals follows by shifting the anchors through a small rectangle and taking its upper edge to infinity: the outer integrand decays quadratically, and the upper boundary in the inner integral has exponential decay for fixed anchor. This gives $V_o'=I^{-1}\int_x^{x+i\infty}IJ_oV_o\,\dd v$ and hence \eqref{eq:outODE}. In addition $V_o-1=O(|x|^{-1})$ and $V_o'=O(|x|^{-2})$.

For $\Imm W>0$, along positive real $x$ this is the uniquely normalized decaying outgoing solution. The Wronskian of two such solutions is a constant times $\Delta^{-(s+1)}$, yet their outgoing asymptotics and derivatives force exponential decay of their Wronskian, so the constant vanishes; the normalization then gives equality. Analytic continuation through positive real $W$ in the fixed neighborhood therefore identifies the outgoing solution at lower-half frequencies. No switch of Stokes ray is made when $\eps$ is complexified. At the limiting real frequency $W=m/2$, the Tricomi solution of Sec.~2 has the canonical asymptotic on the same upper ray, since $-imx$ stays in its canonical sector, and obeys \eqref{eq:volterra} by integrating its equation using that asymptotic. The contraction identifies it with the exact limiting normalized solution. Fixed regular continuation from a large real point to $x=1$ gives holomorphic uniform data there. Their difference from the extremal data is $O(|\eps|)$ by the same fixed-neighborhood Cauchy estimate. This addresses the outgoing normalization at infinity rather than replacing it by data at a finite radius.

\section{Uniform complex matching at one physical radius}
Fix a sufficiently small real center $e>0$ and define the relative disk
\begin{equation}\label{eq:disk}
 D_e=\{\eps:|\eps-e|\le e/50\},\qquad
 x_0=\sqrt e,\quad z_0=e^{-1/2}.
\end{equation}
Both endpoints in \eqref{eq:disk} are fixed throughout this complex disk. The branch $\log(\eps/e)$ is analytic there and near its closure. Complex parameters are used only to estimate the real physical spectral root.

For either $u=z$ or $u=x$, put the radial equation in the form
$u^2R''+a_E(u)uR'+b_E(u)R=0$. The logarithmic variables
\[
 Y=\binom{u^{-P_0}R}{u^{-P_0}(uR'-P_0R)},\qquad
 \frac{\dd Y}{\dd\log u}=\mathcal B Y,\quad
 \mathcal B=\begin{pmatrix}
 0&1\\ -P_0(P_0-1)-a_E P_0-b_E&1-a_E-2P_0
 \end{pmatrix}
\]
give the common Euler matrix $\mathcal B_*=
\left(\begin{smallmatrix}0&1\\-d^2&0\end{smallmatrix}\right)$ since $a_E=2(s+1)$ and $b_E=m^2-\Lambda_*$ in the overlap limit. Its propagator is bounded for all real log increments, and for complex increments with bounded imaginary part, by diagonalization with eigenvectors $(1,\pm id)^T$ and \eqref{eq:d}.

On the positive inner ray $2\le z\le z_0$ and outer ray $x_0\le x\le1$, the exact coefficients give
\begin{align}
 \|\mathcal B_{\rm in}^0-\mathcal B_*\|&\le C/z,&
 \|\mathcal B_{\rm in}^{\eps}-\mathcal B_{\rm in}^0\|&\le C|\eps|z,\label{eq:inn}\\
 \|\mathcal B_{\rm out}^0-\mathcal B_*\|&\le Cx,&
 \|\mathcal B_{\rm out}^{\eps}-\mathcal B_{\rm out}^0\|&\le C|\eps|/x.\label{eq:out}
\end{align}
To verify the inner estimate, \eqref{eq:Kexact} differs from its limiting value $\nu+m(z-1)$ by $O(|\eps|z^2)$; both exact and limiting $K/\eps$ have size $O(z)$ for $|\eps z|$ small. Dividing their squared difference by $z^2-1$ gives $O(|\eps|z)$; the remaining terms in the rescaled potential differ by at most that order, including $\Lambda-\Lambda_*$. The logarithmic coefficients inherit this bound after division by the normalized leading coefficient $1-z^{-2}$ bounded away from zero. Setting $\eps=0$ leaves the $O(1/z)$ Euler deviation. These arguments use only modulus bounds and remain valid in a fixed small sector about the positive $z$ ray, with $|z|$ in place of $z$, $|z|\ge2$ and $|\eps z|$ small. For \eqref{eq:out}, $K_*=mx(1+x/2)$, $K-K_*=O(|\eps|)$ and $\Delta/x^2=1-\eps^2/x^2$. The normalized leading-coefficient error $O(|\eps|^2/x^2)$ is dominated by $O(|\eps|/x)$, and the remaining terms in \eqref{eq:radial} give the same bound. At $\eps=0$ the deviation is $O(x)$. On the whole relative disk $|\eps|\le1.02e$, so these bounds are uniform.

In log variables the limiting deviations are integrable on the overlap paths with fixed bounds, since
\[
 \int_2^{z_0}z^{-1}\,\dd\log z\le 1/2,\qquad
 \int_{x_0}^1x\,\dd\log x\le1 .
\]
The integrated exact-minus-limit errors are $O(\sqrt e)$ in both paths:
\[
 \int_2^{z_0}|\eps|z\,\dd\log z\le1.02\sqrt e,\qquad
 \int_{x_0}^1\frac{|\eps|}{x}\,\dd\log x\le1.02\sqrt e .
\]
Conjugating by the bounded Euler propagator and applying Gronwall gives uniform true and limiting transfer bounds in both directions (the reversed orientation uses the same integrals). Variation of constants between the exact and limiting systems, with the $O(e)$ fixed-endpoint data differences established in Sec.~3, then gives $O(\sqrt e)$ differences in their normalized vectors at $z_0$ and $x_0$.

For $\eps\ne e$, $z_0$ is not the same physical point as $x_0$. To put both vectors at one physical radius, continue the inner exact and limiting data to $z_1=x_0/\eps$ along
\begin{equation}\label{eq:path}
 z(v)=z_0\exp[-v\log(\eps/e)],\qquad 0\le v\le1 .
\end{equation}
The log displacement has length less than $.021$, $|z|\asymp z_0$ and $|\eps z|=O(\sqrt e)$, so the path stays in the same small sector and away from singularities at $z=\pm1$ and log cuts. Both deviations in \eqref{eq:inn} are now $O(\sqrt e)$; the bounded complex Euler transfer and another variation estimate preserve the $O(\sqrt e)$ difference. The ODE on the fixed $v$ interval has holomorphic coefficients and initial data in $\eps,b$ (including the chosen branch of $\log(\eps/e)$), so Picard iteration supplies joint endpoint holomorphy slightly beyond the closed relative disk. For real positive $\eps$ this path lies on the positive ray. Logarithmic derivatives now coincide at one physical point, $zR_z=xR_x$; no distinct-radius comparison is made.

After multiplying the inner vector by $2^{P_0}$ and passing to the constant Euler eigenbasis, the two true normalized vectors differ by $O(\sqrt e)$ from
\begin{align}
 U_{\rm in}&=\left(I_+(x_0/(2\eps))^{id}, I_-(x_0/(2\eps))^{-id}\right),\\
 U_{\rm out}&=\left(O_+x_0^{id},\ O_-x_0^{-id}\right).
\end{align}
In fact $t\sim z/2$ determines the factor $2^{P_0}$, and the inner large-$t$ and outer small-$x$ connection errors, with log derivatives, are $O(1/|z_1|)+O(x_0)=O(\sqrt e)$. All complex phase factors and their reciprocals have bounded modulus because $|\arg\eps|<.021$. Collinearity is exactly the true radial Wronskian-zero condition, since the remaining power normalizations differ only by nonzero scalars. The vectors are jointly holomorphic, and their uniform error bounds imply a true determinant error $O(\sqrt e)$ by bilinearity and bounded leading vectors. The constants in this argument are independent of $e$, $\eps\in D_e$ and the fixed closed $b$-disk.

\section{Reflected characteristic equation and derivative transfer}
The limiting determinant just obtained is
$I_+O_-(2\eps)^{-id}-I_-O_+(2\eps)^{id}$. Its zero is the matched relation $I_-/I_+=(O_-/O_+)(2\eps)^{-2id}$. Substituting \eqref{eq:I} and \eqref{eq:O} gives
\begin{equation}\label{eq:C}
 \begin{aligned}
 \frac{\Gamma(2id-ib)}{\Gamma(-ib)}&=\mathcal C_\eps,\\
 \mathcal C_\eps&=(-im)^{-2id}(2\eps)^{-2id}
 \left(\frac{\Gamma(2id)}{\Gamma(-2id)}\right)^2
 \prod_{\sigma=\pm1}\frac{\Gamma(1/2+\sigma s-im-id)}
 {\Gamma(1/2+\sigma s-im+id)} .
\end{aligned}
\end{equation}
Branch conventions are those fixed above. With $\zeta=i\mathcal C_\eps/\Gamma(2id)$ the gamma recurrence gives
\[
 \frac{\Gamma(2id-ib)}{\Gamma(-ib)}-\mathcal C_\eps
 =H_0(b-\zeta G(b)),\qquad
 H_0=-i\frac{\Gamma(2id-ib)}{\Gamma(1-ib)} .
\]
Dividing the true determinant by its nonzero analytic normalization factors
\[
 I_+ O_+ (2\eps)^{id}H_0
 \frac{\Gamma(-2id)\Gamma(b_h)}{\Gamma(2id)\Gamma(a_h)}
\]
(up to overall sign) is legitimate uniformly on the relative disks and $|b|\le10^{-3}$: all gamma arguments of these factors avoid poles, their reciprocals are bounded, and complex powers have uniformly bounded modulus and inverse modulus. In particular $I_-$ is not divided out. We obtain the exact root equation with holomorphic error on each relative disk,
\begin{equation}\label{eq:true}
 \mathcal F_e(\eps,b)=b-\zeta(\eps)G(b)+E_e(\eps,b)=0,\qquad
 \sup_{D_e,\ |b|\le10^{-3}}|E_e|\le C_*\sqrt e.
\end{equation}
The subscript $e$ denotes the fixed physical endpoint used for that disk. For positive real $\eps$ the resulting zeros are those of the same actual separated boundary value problem.

For clarity the size bounds needed for the root argument are explicit. For $s=-2$ the gamma recurrence and reflection formula give
$|\Gamma(-3/2-iv)\Gamma(5/2-iv)|=\pi/\cosh(\pi v)$ and
$|\Gamma(2id)|^2=\pi/(2d\sinh(2\pi d))$. Since $|(-im)^{-2id}|=e^{-\pi d}$, Eq.~\eqref{eq:C} yields precisely $\zeta(\eps)=B e^{i(\phi_0-2d\log\eps)}$ on the real ray with $B$ in \eqref{eq:B}. The cosh ratio lies between $\tfrac12 e^{-2\pi\min(m,d)}$ and $2 e^{-2\pi\min(m,d)}$; the square-root prefactor lies strictly between $2/3$ and $1$, by \eqref{eq:d}. Thus
\begin{equation}\label{eq:Bbound}
 e^{-4\pi}/3<B<2 e^{-3.8\pi}<2\cdot10^{-5}.
\end{equation}
On $D_e$, $|\zeta|=B e^{2d\arg\eps}<2B$.

On $|b|\le .001$, the digamma recurrence and
$\psi(1+z)=-\gamma_E+\sum_{k\ge1} z/[k(k+z)]$
give $|\psi(2id-ib)|<10$ and $|\psi(1-ib)|<1$. For the first estimate use $|2id-ib|<4.801$, $|2id-ib|>3.799$, $\Ree(2id-ib)\ge-.001$, and $\sum k^{-2}<1.65$; the second follows by inserting $|-ib|\le.001$. Integrating the logarithmic derivative of $G$ along radii from $G(0)=1$ gives
\[
 |G|\le e^{.012}<1.013,\qquad |G'|\le12 e^{.012}<12.16 .
\]
The map $b\mapsto\zeta G(b)$ is a contraction of the closed $.001$ disk strictly into itself for $|\zeta|\le2B$, with factor $2B\,12.16<.0005$. Its unique root $f$ is holomorphic on a neighborhood of that closed $\zeta$ disk, and $f'(0)=1$.

On the fixed circle $|b|=.001$, for sufficiently small $e$, the bound $|\zeta G(b)|+|E_e|\le 2B(1.013)+C_*\sqrt e<.001$ holds. Rouch\'e gives exactly one zero of \eqref{eq:true} counted with multiplicity, necessarily simple, for each $\eps\in D_e$. The implicit branches glue by uniqueness to one holomorphic $b_e(\eps)$ on the relative disk. On the real interval it is the unique physical root in the selected disk; overlapping real intervals identify the same branch. The estimate at the true root using the fixed-point equation is
\[
 |b_e(\eps)-f(\zeta(\eps))|
 \le \frac{C_*\sqrt e}{1-.0005}<2C_*\sqrt e\qquad(\eps\in D_e).
\]
The difference is holomorphic. Cauchy's estimate on the circle of radius $e/100$ about $e$ implies
\[
 \big|e\,\partial_\eps[b_e-f(\zeta)](e)\big|\le200 C_*\sqrt e .
\]
Since $e$ was arbitrary, this proves both uniform root estimates in Theorem~\ref{thm:main}. One does not differentiate the auxiliary choice of endpoint or a family of unmatched real-axis residuals. The derivative is the actual physical derivative by uniqueness on positive real overlap intervals.

\section{Cluster set and conditional flux law}
The identity
\[
 W=\frac{2a+\eps(2-d-i/2+b)}{2(1+\eps)}
\]
with $a_\eps=-\eps/a$ and estimates \eqref{eq:rootval}--\eqref{eq:mainb} yields
\[
 W=1+\frac{\eps}{2}P(\zeta)+O(\eps^{3/2}),\qquad
 W_\eps=\frac12 V(\zeta)+O(\sqrt\eps).
\]
The second formula follows by differentiating the exact rational identity, not the undifferentiated first expansion. Consequently
\[
 L=-\eps\Ree P+O(\eps^{3/2}),\quad
 W_\chi=-\frac{a}{\eps}W_\eps=-\frac{V}{2\eps}+O(\eps^{-1/2}),\quad
 1/W=1+O(\eps).
\]
Substitution in \eqref{eq:sens} proves \eqref{eq:mainS}. Every phase on $|\zeta|=B$ occurs on a sequence of positive $\eps$ tending to zero, since $\phi_0-2d\log\eps$ winds indefinitely. Compactness with the uniform vanishing error proves exact equality of the cluster set and the circle image; boundedness is immediate.

We show that the image is not a point. The contraction gives $|f|\le1.013B$ on the circle, so $\Ree P<0$. If $\Ree P\,V$ were a zero constant on the circle, $V$ would vanish there and hence identically, contradicting $V(0)=p_0$. If it were a nonzero constant $C_0$, then the holomorphic $V/C_0$ would have real boundary values; its imaginary harmonic part would vanish in the disk by the maximum principle. This implies $V$ is constant, contrary to $V'(0)=1-2id\ne0$.

A quantitative estimate uses $|f-\zeta|\le13 B^2$ from the fixed-point equation and the $G'$ bound, and its exact derivative $\zeta f'=f/(1-\zeta G'(f))$ gives
\[
 |\zeta f'-\zeta|
 \le \frac{(13+12.16)B^2}{1-12.16B}<26B^2
 \quad (|\zeta|=B).
\]
It follows that
$|V-[p_0+(1-2id)\zeta]|<138B^2$ and $|V|<2.51$ using \eqref{eq:d} and \eqref{eq:Bbound}. At $\zeta=\pm iB$ one has $\Ree P=-d+O(13B^2)$; the first-order predictions for $\mathcal S$ differ in modulus by $d\sqrt{1+4d^2}B>7.46B$. Each point's prediction error is at most $(2.4\cdot138+13\cdot2.51)B^2/2<182B^2$. Their actual limiting separation therefore exceeds $7B>7e^{-4\pi}/3$. Setting reflection to zero means $f=0$ and yields $\mathcal S_0=-1+d^2/2+id/4$; the same bounds imply $|\mathcal S-\mathcal S_0|<12B$ on the circle. Smallness of this deviation, unlike vanishing of it, is compatible with a finite-spin numerical approximation to the reflection-free value.

For the alternative trajectory \eqref{eq:may} the identity
\[
 \widetilde L-L=-\frac{m(\Imm W)^2}{|W|^2\Ree W}=O(\eps^2)
\]
is exact before taking the order estimate. Since $W_\chi/W=O(\eps^{-1})$, the sensitivities differ by $O(\eps)$ and have identical cluster sets. This completes the proof of Theorem~\ref{thm:main}.

\section{Relation to previous work and scope}
The companion study \cite{TaoDetuning} establishes the uniform physical matching and a two-mode detuning floor. The present result instead concerns one local principal root, and needs relative complex extremality disks and a logarithmic derivative estimate to treat the stipulated absorption sensitivity. The frequency comparison is proved here for the operative domain.
May et al.~\cite[Sec.~II and Appendix A.5]{May} consider a prescribed changing Kerr background to isolate the absorption-induced effect on ringdown. Their complex-frequency ratio in Eq.~(64) is $m\Ree\omega/|\omega|^2$, not $m/\Ree\omega$. Our result applies to both instantaneous differential laws with the specified local frequency, but does not model their time-dependent perturbation experiment or infer its waveform.

Zhang~\cite[Supplement, S4, Eqs.~(S14)--(S18)]{Zhang} already derives a reflected leading matching equation with a rotating logarithmic phase and relates it to the odd-order detuning problem. Our expression \eqref{eq:C} agrees with its leading relation for the fundamental: the outer factor is $e^{-\pi d}m^{-2id}$, and $8(1-\chi)=4\eps^2(1+O(\eps^2))$ gives the same leading phase. Their leading frequency scaling uses $\sqrt{(1-\chi)/2}=\eps/2+O(\eps^3)$; the exact $\kappa$ here differs from $\eps/2$ by $O(\eps^2)$. No novelty is claimed for the existence of the reflected term or the matching equation. The distinctive step here is the derivative transfer from this relation to the actual local physical spectral root, establishing the nonconstant limiting sensitivity under the stated trajectories. We make no claim about global branch tracking from Schwarzschild, dominance over other modes, nonlinear evolution, or a quantitative finite-spin cutoff.

\paragraph{Reproducibility.}
The supplied source archive includes an exact SymPy and rational arithmetic checker of the two reduced connection equations, outgoing leading cancellation, and two constants used in the proof. It is a check of algebra, not a substitute for the complex-domain analytic estimates.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation.

\end{document}